\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\title{Block Inequalities for Mixed Intrinsic Volumes and Sharp-Order Stability}
\author{Ma Yicen}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We present a candidate proof of a block version of the reverse Alexandrov--Fenchel inequality conjectured by Betke and Weil. For a family of compact convex sets and a partition of its labels, the coefficient of the squarefree mixed intrinsic volume is bounded by the product of the corresponding block coefficients. The argument deforms a Cartesian product to a Minkowski sum and uses a first-variation identity in which the exterior-angle derivatives cancel. For positive block coefficients, the proposed equality characterization is orthogonality of their direction spaces. We also derive quantitative projection stability, inradius-normalized geometric stability of sharp order, and a restricted fractional-partition inequality involving zonoids. Independent mathematical review remains pending. This manuscript is an English adaptation of the original research manuscript archived at \url{https://doi.org/10.5281/zenodo.25657561}.
\end{abstract}

\section{Statement and normalization}
Let $A$ be a finite label set, $k=|A|\le n$, and let $K_j\subset\R^n$ be nonempty compact convex sets. Labels need not correspond to distinct sets. For $S\subset A$ set
\[
 x_S=\prod_{j\in S}x_j,\qquad \Phi(S)=[x_S]V_{|S|}\left(\sum_{j\in S}x_jK_j\right),\qquad \Phi(\varnothing)=1.
\]
Here $V_a$ is the $a$th intrinsic volume. For a partition $A=B_1\sqcup\cdots\sqcup B_m$ into nonempty blocks, write $a_i=|B_i|$ and $L_i=\sum_{j\in B_i}\spn(K_j-K_j)$.
\begin{theorem}[Block inequality]\label{thm:block}
One has
\[
 \Phi(A)\le\prod_{i=1}^m\Phi(B_i).
\]
If all block coefficients are positive, equality holds exactly when the spaces $L_i$ are pairwise orthogonal. If $k=n$, equality also implies $\dim L_i=a_i$. If any block coefficient is zero, both sides are zero.
\end{theorem}
When $k=n$ and every set in block $B_i$ equals $C_i$, this becomes
\[
 \frac{n!}{a_1!\cdots a_m!}V(C_1[a_1],\ldots,C_m[a_m])\le\prod_i V_{a_i}(C_i),
\]
the Betke--Weil conjecture as formulated in \cite[Conjecture 1.1]{BH}. For segments and singleton blocks it is Hadamard's determinant inequality. The block statement retains the mixed coefficients internal to each group.

Let $B^n$ be the Euclidean unit ball, $\kappa_j=\vol_j(B^j)$, and $\kappa_0=1$. With mixed volume normalized by $V(K[n])=\vol_n(K)$, the Steiner formula gives, for $a=|S|$,
\[
 \Phi(S)=\frac{n!}{(n-a)!\kappa_{n-a}}V((K_j)_{j\in S},B^n[n-a]).
\]
Accordingly, $\Phi$ is translation invariant, Minkowski linear and monotone in each labeled set, and continuous for Hausdorff convergence \cite{Schneider}. For $a$ segments it is the $a$-dimensional volume of their parallelotope. Intrinsic volumes are unchanged by isometric embedding in a larger Euclidean space.

For full-dimensional polytopes put $P(x)=\sum_{j\in S}x_jK_j$, with all $x_j>0$. Its face exposed by $u$ is $F(x)=\sum_{j\in S}x_jF(K_j,u)$. Its normal cone is the intersection of the individual cones. Thus the face indices, cones and direction spaces $T_F=\spn(F-F)$ do not depend on positive $x$. If $\dim F=a$, put
\[
 w_F=[x_S]\vol_a(F(x))\ge0,\qquad
 \gamma(F)=\int_{N_F}e^{-\pi\norm y^2}\,dy .
\]
The nonnegativity follows because after translations into $T_F$ the coefficient is $a!$ times a mixed volume. The Gaussian integral is taken in $T_F^\perp$. The face formula is
\[
 \Phi(S)=\sum_{\dim F=a} w_F\gamma(F).
\]
Indeed the points at distance at most $r$ from $P(x)$ whose nearest point belongs to $\relint F$ form $\relint F+(N_F\cap rB^n)$. The volume of that portion is $\vol_d(F)\kappa_{n-d}r^{n-d}\gamma(F)$, for $d=\dim F$, since cone solid-angle fractions agree with Gaussian fractions. Comparing coefficients in Steiner's formula establishes the face formula. In particular, the weights are nonnegative because of mixed-volume positivity, not merely because an entire polynomial is nonnegative.

\section{First variation}
\begin{lemma}\label{lem:variation}
Let $Q_t=A_tQ$ for a full-dimensional polytope $Q\subset\R^D$ and a smooth invertible matrix path. Put $B=\dot A_t A_t^{-1}$. With faces, cones and direction spaces measured at time $t$,
\[
 \frac{d}{dt}V_a(Q_t)=\sum_{\dim F=a}\gamma(F)|F|\tr(B\Pi_{T_F})
 =\sum_{\dim F=a}\gamma(F)\frac{d|F|}{dt}.
\]
\end{lemma}
\begin{proof}
Here are two derivations. First, infinitesimally the cone is transported by $I-hB^*+o(h)$. Writing $W=T_F^\perp$ and $g(y)=e^{-\pi\norm y^2}$, differentiating its tangent Jacobian and Gaussian density yields
\[
 \dot\gamma(F)=-\int_{N_F}\operatorname{div}_W(g(y)\Pi_WB^*y)\,dy.
\]
Truncate by a ball and apply divergence; the spherical boundary vanishes in the limit by Gaussian decay. The remaining cone facets are $N_G$ for $(a+1)$-faces $G\supset F$. If $\nu_{F,G}$ is the outward unit conormal to $F$ in $G$, the cone outward conormal along $N_G$ is $-\nu_{F,G}$, by the support inequalities. For each $G$ the weighted contributions sum to
\[
 \int_{N_G}g(y)\ip{y}{B\sum_{F\text{ facet of }G}|F|\nu_{F,G}}\,dy=0
\]
by the divergence theorem in $G$. Exterior angles for one-dimensional normal cones and for the full face are constant. Differentiating the face formula therefore leaves only the face-volume derivative. This derivative divided by face volume is $\tr(B\Pi_{T_F})$, by differentiating the Gram determinant. See also \cite{Schlafli}.

For a second derivation let $p(x)$ denote projection onto $Q_t$ and $f(x)=e^{-\pi\dist(x,Q_t)^2}$. Comparison using the minimizing points at adjacent times and their continuity gives
\[
 \partial_t\dist(x,Q_t)^2=-2\ip{x-p}{Bp},\qquad \partial_tf=-\ip{\nabla f}{Bp}.
\]
Weak integration by parts, using that $p$ is Lipschitz, gives $\partial_t\int f=\int f\tr(BDp)$. Almost everywhere in the projection region for face $F$, $Dp=\Pi_{T_F}$. The decomposition into $\relint F+N_F$ gives $\int f=\sum_a V_a(Q_t)$, the Wills functional \cite{Wills}. Apply this to $rQ_t$ and compare the powers $r^a$. Local boundedness of $Q_t$ provides integrable Gaussian envelopes for the derivatives; interpolation at $D+1$ distinct positive $r$ justifies differentiation of coefficients.
\end{proof}

\section{Product deformation}
For full-dimensional polytopes let $P_i(x)=\sum_{j\in B_i}x_jK_j$, $P(x)=\prod_i P_i(x)$, and $D=mn$. On $(\R^n)^m$ define
\[
 Sy=\sum_i y_i,\qquad G_t=(1-t)I_D+tS^*S,\qquad A_t=G_t^{1/2},\qquad C(t)=[x_A]V_k(A_tP(x)).
\]
For $0\le t<1$, $A_t$ is positive definite and preserves all within-block inner products. At $t=0$, the Wills functional is multiplicative on Cartesian products by additivity of squared distance. Comparing $x_A$, using degree homogeneity, gives $C(0)=\prod_i\Phi(B_i)$. At $t=1$, $A_1y\mapsto Sy$ is a well-defined isometry of images since their Gram forms agree, hence $C(1)=\Phi(A)$. Continuity of intrinsic volumes and coefficient extraction by interpolation give continuity through $t=1$.

A product face is $F=\prod_i F_i$. Let $U_i$ have orthonormal columns spanning $T_{F_i}$ and let $U=\operatorname{diag}(U_i)$. Set
\[
 H_F=U^*(S^*S-I_D)U,\qquad J_F(t)=\sqrt{\det(I+tH_F)}.
\]
The transformed face volume is $J_F(t)\prod_i|F_i(x)|$ and its normal cone is $(A_t^{-1})^*N_F$. Lemma \ref{lem:variation} for fixed $x$, followed by extraction of the coefficient and selection of block degrees, gives
\[
 C'(t)=\sum_{\dim F_i=a_i\ \forall i}\gamma_t(F)J'_F(t)\prod_i w_{F_i}.
\]
The diagonal blocks of $H_F$ vanish. If $\lambda_l$ are its eigenvalues, $\sum_l\lambda_l=0$ and
\[
 \frac{J'_F(t)}{J_F(t)}
 =\frac12\sum_l\frac{\lambda_l}{1+t\lambda_l}
 =-\frac t2\sum_l\frac{\lambda_l^2}{1+t\lambda_l}\le0.
\]
All denominators are positive; every weight is nonnegative. Consequently $C'(t)\le0$, proving the inequality. Approximation by full-dimensional polytopes extends it to general compact convex sets. The zero-coefficient case then follows by positivity. Note that angle derivatives cancel only after summing all faces of a fixed dimension at fixed $x$; the argument does not assume the angle of an individual face to be constant.

\section{Quantitative strictness and equality}
For positive $\Phi(S)$ define
\[
 M(S)=\frac{\sum_{\dim F=|S|}w_F\gamma(F)\Pi_{T_F}}{\Phi(S)},\quad M_i=M(B_i),\quad
 c=\sum_{i<j}\tr(M_iM_j).
\]
Thus $0\le M(S)\le I$, $\tr M(S)=|S|$. The following bound will also yield a continuous definition for general compact convex sets.
\begin{lemma}\label{lem:defect}
Set $D=mn$, $b=(D+m)(D+m+1)$ and $\delta=1-\Phi(A)/\prod_i\Phi(B_i)$. Then $\delta\ge c/b$.
\end{lemma}
\begin{proof}
For an invertible $A'$ and subspace $T$, its tangent volume factor $J_T(A')$ and the complementary normal volume factor satisfy
\[
 J_{T^\perp}((A'^{-1})^*)=J_T(A')/|\det A'|.
\]
Use bases adapted to $T$ and $A'T$ so $A'$ is block upper triangular; the identity follows from the second diagonal block. Applying this identity to the transformed normal cone gives
\[
 \gamma_t(F)=\frac{J_F(t)}{\det A_t}\int_{N_F}
 e^{-\pi\norm{A_t^{-1}y}^2}dy
 \ge\frac{J_F(t)}{\det A_t}(1-t)^{(D-k)/2}\gamma_0(F).
\]
Here $G_t\ge(1-t)I$, $\det A_t\le1$ from $\tr G_t=D$, and $J_F^2\ge(1-t)^k$. In particular $J_F\gamma_t\ge(1-t)^D\gamma_0$. As $S^*S\le mI$,
$1+t\lambda_l\le1+(m-1)t\le(1-t)^{-(m-1)}$.
Furthermore
\[
 \tr H_F^2=2\sum_{i<j}\norm{U_i^*U_j}_F^2
 =2\sum_{i<j}\tr(\Pi_{T_{F_i}}\Pi_{T_{F_j}}).
\]
Normalization by $C(0)$ gives independent face distributions with means $M_i$, since $\gamma_0(F)=\prod_i\gamma(F_i)$. Hence
\[
 -C'(t)/C(0)\ge t(1-t)^{D+m-1}c.
\]
Integration to $1$ yields the desired $1/b$ factor.

For continuity, with $p(z)$ the projection onto $P(x)$ and $y=z-p(z)$, integrate the derivative of $ye^{-\pi\norm y^2}$ using $(Dp)y=0$ almost everywhere. This gives
\[
 \Phi(S)M(S)=[x_S]\int_{\R^n}(I-2\pi yy^*)e^{-\pi\norm y^2}\,dz.
\]
Before extracting the coefficient the integral agrees with $\int Dp\,e^{-\pi\norm y^2}$, which for polytopes is a polynomial of degree at most $n$ by the face formula. Projection converges pointwise under Hausdorff convergence of compact convex sets, and Gaussian envelopes give dominated convergence at each positive $x$. Fixed-grid interpolation gives the unique continuous extension, including the inequality above.
\end{proof}

Let $L(S)=\sum_{j\in S}\spn(K_j-K_j)$. We show $\operatorname{im}M(S)=L(S)$ when $\Phi(S)>0$. For a unit vector $u$, put $D_s=I+(s-1)uu^*$, $s>0$. For a face direction $T$ with $q=\norm{\Pi_Tu}^2$,
\[
 J_T(D_s)=\sqrt{1+(s^2-1)q},\qquad (d/ds)J_T(D_s)=sq/J_T(D_s).
\]
The face variation implies monotonicity of $\Phi(D_s S)$ in $s$ (the notation means applying $D_s$ to every set). Shrinking orthogonal complement directions successively and passing to limits yields
\[
 \Phi(\Pi_H S)\le\Phi(S)
\]
for every subspace $H$. For $s\ge1$, the normal-cone change of variables gives
$J_T(D_s)\gamma(F)/s\le\gamma_s(F)\le J_T(D_s)s^{n-a}\gamma(F)/s$ with $a=|S|$. Multiply by the face-volume derivative, sum positive weights and integrate. Thus for $R>1$,
\[
 (R-1)u^*M(S)u\le \frac{\Phi(D_R S)}{\Phi(S)}-1
 \le \left(\int_1^R s^{n-a}ds\right)u^*M(S)u.
\]
If $u\perp L(S)$, the stretch only translates the sets, so $M(S)u=0$.

Conversely, positive mixed coefficient implies $\dim L(J)\ge |J|$ for every $J\subset S$. Otherwise scale variables of $J$ simultaneously by $t$. The positive coefficient forces the volume polynomial with an added unit ball to grow at least as $t^{|J|}$; after translations only $\dim L(J)$ directions grow, a contradiction. We can choose independent $v_j\in K_j-K_j$. Induct on labels: if a proper nonempty $J$ has equality, choose inside $J$ and quotient by $L(J)$, where the remaining dimension inequalities persist. Otherwise choose a nonzero vector from one label and quotient by its line; all strict inequalities lose at most one dimension. If $u\not\perp L(S)$, perturb one of these vectors by a sufficiently small convex combination with a difference vector having nonzero $u$ component. The vectors remain independent. They represent actual segments in the sets. For their span $T$ and initial parallelotope volume $d_0>0$, monotonicity gives
\[
 \Phi(D_R S)\ge d_0\sqrt{1+(R^2-1)\norm{\Pi_Tu}^2}\longrightarrow\infty.
\]
The preceding integral bound excludes $u^*Mu=0$. Therefore $\ker M=L(S)^\perp$. If $\delta=0$, Lemma \ref{lem:defect} forces every $\tr(M_iM_j)=\norm{M_i^{1/2}M_j^{1/2}}_F^2=0$, hence pairwise orthogonality of the images. The converse follows by the isometry between the orthogonal sum and product. When $k=n$, $\dim L_i\ge a_i$ and orthogonality force equality in all these dimension bounds. This completes Theorem \ref{thm:block}.

\section{Mixed projection stability}
\begin{theorem}\label{thm:projection}
Suppose $k=n$ and $\Phi(B_i)>0$. There is an orthogonal decomposition $\R^n=H_1\oplus\cdots\oplus H_m$, $\dim H_i=a_i$, with
\[
 \sum_i\eta_i\le 8b\delta,\qquad
 \eta_i=1-\Phi(\Pi_{H_i}B_i)/\Phi(B_i)\ge0.
\]
\end{theorem}
\begin{proof}
For $|S|=a$ and $\dim H=a$, contract by $A_s=\Pi_H+s\Pi_{H^\perp}$, $0<s\le1$. If $J_s=J_{T_F}(A_s)$, the normal change-of-variables formula and $\norm{A_s^{-1}y}\le\norm y/s$ yield $\gamma_s(F)\ge J_s\gamma(F)$ because the normal cone dimension is $n-a$. Multiply by $w_FJ_s$ and sum, then pass to $s=0$. With $j_F=J_{T_F}(\Pi_H)$,
\[
 \Phi(\Pi_H S)\ge\sum_Fw_Fj_F^2\gamma(F).
\]
The principal angles $\theta_l$ satisfy
$1-j_F^2=1-\prod_l\cos^2\theta_l\le\tr((I-\Pi_H)\Pi_{T_F})$.
Consequently, by continuity,
\[
 0\le1-\Phi(\Pi_H S)/\Phi(S)\le\tr((I-\Pi_H)M(S)).
\]
This projection estimate may also be compared with \cite[Proposition 3.1]{Flags}.

Independently sample the faces of the polytopal blocks with their normalized weights; write the sampled frames as $U_i$, $R_i=U_iU_i^*$, with $\mathbb E R_i=M_i$. Set $X=\sum_i\tr((I-R_i)M_i)$ and $Y=\sum_{i<j}\tr(R_iR_j)$. Since $\tr(\sum M_i)=n$, $\tr((\sum M_i)^2)\ge n$; hence $\mathbb E X\le2c$, $\mathbb E Y=c$. Choose a sample with $2X+4Y\le8c$. Concatenate the $U_i$ into a square matrix $U=L\Sigma R^*$, and let $Q=LR^*$ be the corresponding orthogonal matrix. Even if $U$ is singular,
\[
 \norm{U-Q}_F^2=\sum_l(\sigma_l-1)^2\le\norm{U^*U-I}_F^2=2Y.
\]
Take $H_i=\operatorname{im}Q_i$ from the column blocks. Inserting $I=(I-R_i)+R_i$ and using $M_i\le I$,
\[
 \tr((I-\Pi_{H_i})M_i)\le2\tr((I-R_i)M_i)+2\norm{U_i-Q_i}_F^2.
\]
Sum and apply Lemma \ref{lem:defect}. Approximation and compactness of the orthogonal group extend to general compact convex sets.
\end{proof}

\section{From projection loss to chord bounds}
Let $1\le a<n$, $\dim H=a$, $P=\Pi_H K$, $p=\vol_a(P)>0$. Let $r_a(K)$ be the supremal radius of an $a$-dimensional Euclidean ball contained in $K$ in any affine $a$-plane. Write
\[
 \eta=1-p/V_a(K),\quad \rho=\sqrt{(1-\eta)^{-2}-1},\quad
 h=\max\{\norm w:w\in(K-K)\cap H^\perp\}.
\]
For unit $e\in H$, set $\ell_e=\max\{t:te\in P-P\}$.
\begin{lemma}\label{lem:chord}
$h\le2a^2r_a(K)\rho$. If $v+w\in K-K$, $v\in H$, $w\in H^\perp$, choose $e$ in the direction of $v$ (arbitrary when zero). Then $\norm w\le a\rho\ell_e$.
\end{lemma}
\begin{proof}
If $h>0$, project onto $H\oplus\R u$ for a longest vertical chord direction $u$, then Steiner symmetrize about $H$. Neither operation increases $V_a$ (see \cite[Eq. (15)]{BH}). The resulting body contains $P$ and $z\pm hu/2$, $z\in P$. If $P$ is polytopal and $z$ interior, let $f_j$ be the facet $(a-1)$-volumes and $d_j$ their support-plane distances to $z$. The double cone has $V_a$ equal to half its surface area, so the triangle inequality in two dimensions gives
\[
 V_a(K)\ge \frac1a\sum_j f_j\sqrt{d_j^2+h^2/4}
 \ge\sqrt{p^2+(hV_{a-1}(P)/a)^2},
\]
using $\sum f_jd_j=ap$ and $\sum f_j=2V_{a-1}(P)$. With $R=r_a(P)$, the polytopal side prisms of height $R$ cover $P$: distance of any interior point to its nearest supporting facet plane is at most $R$, and its perpendicular foot lies in that facet. Thus $p\le2RV_{a-1}(P)$. Both estimates extend by approximation to general $P$ and boundary $z$. We get $h\le2aR\rho$. Lift the vertices of a regular simplex inscribed in the inball of $P$ to $K$. The projection of the lifted simplex is bijective and nonexpanding, so the lifted incenter has distance at least $R/a$ to its boundary. Therefore $R\le ar_a(K)$.

For $w\ne0$ let $u=w/\norm w$, $B=\Pi_{H\cap e^\perp}P$ and $Q=\Pi_{(H\cap e^\perp)\oplus\R u}K$. In $H\oplus\R u$, the Cauchy projection formula and the triangle inequality for the pairs $(|\nu\cdot u|,|\nu\cdot e|)$ give $p^2+\vol_a(Q)^2\le V_a(K)^2$ (extend to degenerate cases by continuity). Fiber length of $Q$ over $B$ is concave, attaining at least $\norm w$ at one point. Integrating its lower bound over homothetic copies of $B$ about this point gives $\vol_a(Q)\ge \norm w\vol_{a-1}(B)/a$. Since $p\le\ell_e\vol_{a-1}(B)$, the second claim follows. For $a=1$ the zero-dimensional volume of a point is $1$.
\end{proof}

\section{Sharp-order geometric stability}
Write $[E_1,\ldots,E_m]$ for the absolute determinant obtained by concatenating orthonormal bases of subspaces with total dimension $n$.
\begin{theorem}\label{thm:stability}
Suppose $k=n$, $m\ge2$, all labels in $B_i$ correspond to $C_i$, and $V_{a_i}(C_i)>0$. If $\delta\le1/(16b)$, there are $a_i$-planes $E_i$ such that for all $q_i\in C_i$,
\begin{align*}
 d_H(C_i-q_i,\Pi_{E_i}(C_i-q_i))
 &\le2(a_i+1)a_i^2\sqrt{48b\delta}\,r_{a_i}(C_i),\\
 1-[E_1,\ldots,E_m]&\le192n^3 b\delta.
\end{align*}
For fully orthogonal planes $H_i$ the first bound can instead be taken as $a_i\sqrt{48b\delta}\operatorname{diam}(C_i)$.
\end{theorem}
\begin{proof}
Use the notation of Lemma \ref{lem:chord} for an individual block. By the symmetric John ellipsoid theorem \cite{Ball}, choose $E\subset P-P\subset\sqrt a E$, with orthonormal axes $e_j$ and semiaxes $r_j$. Let $\ell_j=\ell_{e_j}\ge r_j$ and lift each longest chord to $\ell_je_j+w_j\in K-K$. Define $Te_j=w_j/\ell_j$ and $L=\{v+Tv:v\in H\}$. The lemma gives $\norm T_F^2\le a^3\rho^2$. Any $v\in P-P$ can be written $v=\sum c_j\ell_je_j$ with $\sum|c_j|\le a$. For a chord $v+w\in K-K$,
\[
 w-Tv=(v+w)-\sum_jc_j(\ell_je_j+w_j)\in (a+1)(K-K)\cap H^\perp.
\]
Thus $\dist(v+w,L)\le(a+1)h$. Pair every $x-q$ with its orthogonal projection to get the Hausdorff bound from Lemma \ref{lem:chord}; the same lemma gives the diameter bound for $H$.

Theorem \ref{thm:projection} gives $\sum_i\eta_i\le8b\delta\le1/2$, so $\rho_i^2\le6\eta_i$. Construct the graph spaces $E_i$ over its orthogonal $H_i$. Concatenate their orthonormal graph bases, using the factor $(I+T_i^*T_i)^{-1/2}$, into $U$, and the original orthogonal bases into $Q$. A singular slope $s$ contributes $2-2/\sqrt{1+s^2}\le s^2$ to squared distance. With singular values $\sigma_l$ of $U$, the trace inequality yields
\[
 d=\sum_l(\sigma_l-1)^2\le\norm{U-Q}_F^2\le\sum_i\norm{T_i}_F^2\le48n^3b\delta.
\]
As $\sum\sigma_l^2=n$, $\sum(\sigma_l-1)=-d/2$. If $d\ge1/4$, $1-|\det U|\le4d$ trivially. Otherwise $\sigma_l>1/2$, and $\log x\ge x-1-(x-1)^2$ for $x\ge1/2$ gives $\log|\det U|\ge-3d/2$. Again $1-|\det U|\le4d$.
\end{proof}

\subsection{Examples showing optimal orders}
In $\R^2$, let $K=\operatorname{conv}\{-e_1,e_1,he_2\}$, $0<h\le1$, and $I=[0,e_2]$. Then $V_1(K)=1+\sqrt{1+h^2}$, $2V(K,I)=2$, $r_1(K)=1$, and
$\delta=h^2/(1+\sqrt{1+h^2})^2$.
The minimal width of this triangle is $h$: for a unit normal $(x,y)$ the width is at least $\max(2|x|,|x|+h|y|)\ge h$. Hence its maximum distance to any affine line is at least $h/2$, attained by the horizontal midline. The ratio $(h/2)/(r_1(K)\sqrt\delta)$ tends to $1$, excluding any higher uniform exponent.

In $\R^4$ let $0<s<1$, $R=1/s$, $f=se_1+\sqrt{1-s^2}e_3$,
\[
 C_1=[-R,R]e_1+[-1,1]e_2,\qquad C_2=[-R,R]f+[-1,1]e_4.
\]
Both have $r_2=1$, $V_2=4R$; for two labels per block, $\delta=1-\sqrt{1-s^2}\sim s^2/2$. If two affine planes approximate the rectangles within $C\sqrt\delta$ with fixed $C$, differences of their long-axis endpoints imply that $e_1,f$ are within $O(s^2)$ of their direction spaces. Normalized projected unit vectors $u_1,u_2$ have inner product $s+O(s^2)$. Complete each to an orthonormal basis. Gram--Schmidt gives $[E_1,E_2]\le\sqrt{1-\ip{u_1}{u_2}^2}$, and hence $1-[E_1,E_2]\ge(1-o(1))\delta$. Thus fully orthogonal planes cannot in general preserve inradius-normalized distance of square-root order, and the linear joint-volume loss under that distance requirement is optimal.

\section{A restricted fractional-partition extension}
Let positive weights $\lambda_S$ on nonempty subsets satisfy $\sum_{S\ni j}\lambda_S=1$ for every label. Let $Z$ be a subset of labels whose sets are zonoids (limits of finite Minkowski sums of segments up to translation), and $R=A\setminus Z$.
\begin{theorem}\label{thm:fractional}
Put $w_T=\sum_{S:S\cap R=T}\lambda_S$ for nonempty $T\subset R$. If a random partition of $R$ exists such that each $T$ occurs as an entire block with probability $w_T$, then
$\Phi(A)\le\prod_S\Phi(S)^{\lambda_S}$.
This condition holds automatically if $|R|\le2$.
\end{theorem}
\begin{proof}
First assume $K_j=[0,v_j]$ for $j\in Z$. Write $D(J)$ for the parallelotope volume and $H_J=\spn\{v_j:j\in J\}^\perp$. Integrating along segment directions proves
\[
 \Phi(A)=D(Z)\Phi(\Pi_{H_Z}R),\quad
 \Phi(S)=D(S\cap Z)\Phi(\Pi_{H_{S\cap Z}}(S\cap R)).
\]
Indeed $\vol_n(K+t[0,v])=\vol_n(K)+t\norm v\vol_{n-1}(\Pi_{v^\perp}K)$; iterate and extract coefficients with a ball variable. If the vectors of $Z$ are dependent the left side vanishes. Otherwise order $Z$; the successive Gram--Schmidt distances using all previous vectors are at most the distances using only previous vectors of $S$. Weighting products gives $D(Z)\le\prod_S D(S\cap Z)^{\lambda_S}$. By the block inequality for each random partition, then the projection inequality since $H_Z\subset H_{S\cap Z}$,
\[
 \Phi(\Pi_{H_Z} R)\le\prod_S\Phi(\Pi_{H_Z}(S\cap R))^{\lambda_S}
 \le\prod_S\Phi(\Pi_{H_{S\cap Z}}(S\cap R))^{\lambda_S}.
\]
Zero factors cause no problem by monotonicity and the partition inequality. Multiply to obtain the segment case. For zonoids first replace each by a finite sum of segments, expand the left by multilinearity, and sum the right one label at a time using H\"older with exponents $1/\lambda_S$ for the factors containing that label. The reciprocals sum to one. Iteration and Hausdorff continuity complete the extension. For two residual labels join them with probability $w_R$, separate them otherwise; for zero or one label the claim is immediate.
\end{proof}
This method does not cover the three arbitrary-label example with the three pairs of weight $1/2$: a partition contains at most one pair, although the required expected pair count is $3/2$. The normalization and hypotheses of \cite[Corollary 1.6]{HMWX}, concerning mixed volume with a background body, differ; no implication in either direction is asserted.

\section{Independent numerical illustrations in the source archive}
For $n=4$ and blocks $\{1,2\},\{3,4\}$ take four simplices with vertices the origin and the rows of
\[
\begin{pmatrix}3&1&0&0\\0&3&1&0\\1&0&2&1\\0&1&-1&4\end{pmatrix},\quad
\begin{pmatrix}2&-2&0&4\\-1&2&-2&3\\-1&2&2&0\\-3&-3&1&2\end{pmatrix},
\]
\[
\begin{pmatrix}5&1&3&1\\1&3&-2&-1\\-2&2&4&3\\-1&1&2&4\end{pmatrix},\quad
\begin{pmatrix}4&-4&-4&-2\\-3&0&-4&-1\\-4&3&-1&2\\0&2&-2&-1\end{pmatrix}.
\]
Lift vertex $p_{i,j}$ to height $\epsilon^{5(i-1)+j}$ for formal small positive $\epsilon$. Upper faces give a mixed subdivision whose type is unchanged for positive scalings. The selected edge directions of a cell are independent: otherwise a rational linear relation on the support equations would give a nontrivial relation among distinct formal height powers. Thus full-dimensional cells have dimensions summing to four; only cells selecting one edge from each simplex contribute to $[x_1x_2x_3x_4]$.

Of $10^4$ edge choices, $9910$ have nonzero determinant. Solve the supporting equations by Cramer's rule and test the remaining vertices by the lowest nonzero coefficient in $\epsilon$. There are fourteen contributing cells, with exact determinant sum
\[
606+468+54+314+204+102+64+184+838+259+120+77+9+55=3354.
\]
A separate floating-point face calculation uses 39 and 33 block faces (1287 product faces); each block weight is the area of its two edge vectors. For normal ray matrix $N$, the transformed Gaussian orthant probability has covariance $(N^*G_t^{-1}N)^{-1}$, since coordinates of a standard Gaussian in the transformed ray span are $(W^*W)^{-1}W^*g$, $W=(A_t^{-1})^*N$. Standardize to correlation $R$, integrate along $R_s=I+s(R-I)$ starting from probability $1/16$. Differentiating the Gaussian density in a correlation coefficient and integrating by parts over the orthant gives
\[
 \sum_{i<j}\frac{R_{ij}}{2\pi\sqrt{1-s^2R_{ij}^2}}
 \left(\frac14+\frac{\arcsin r_{ij}(s)}{2\pi}\right),
\]
where $r_{ij}(s)$ is the conditional correlation of the remaining two coordinates given coordinates $i,j$ zero (Schur complement). The archived script uses Gauss--Legendre quadrature after $s=1-y^2$. The observed ratios are:
\[
\begin{array}{c|rrrrrr}
t&0&.25&.50&.75&.9999&1\\\hline
C(t)/C(0)&1&.971049&.880504&.712675&.355791&.355037
\end{array}
\]
The individual coefficients are approximately $72.583337$ and $130.152409$, with product $9446.896148$. Alternating differences of 16 convex hull volumes give $3353.99999999994$ at $t=1$. Central differences of step $2\cdot10^{-5}$ at $.12,.31,.54,.75,.91$ differ from the differentiated face sum by at most about $8.77\cdot10^{-10}$ after division by $C(0)$. The exact integer computation and floating-point illustrations are separate from the mathematical proof.

\section{Scope, sources and disclosure}
Betke and Weil introduced this direction in \cite{BW}; the precise conjecture follows \cite[Conjecture 1.1]{BH}. Theorems 1.3 and 1.5 there concern some zonoid cases. Theorem 1.6 gives square-root distance and joint-volume bounds for zonoids; Theorem 5.1 allows one arbitrary body with an eighth-power joint-volume error. Their deficit assumption $1/(1-\delta)\le1+\varepsilon$ is comparable to ours for small deficits. Our Theorem \ref{thm:stability} uses $a_i$-ball radii and linear joint-volume loss. The main points for independent scrutiny are the cancellation in Lemma \ref{lem:variation}, coefficient selection in the product deformation, and the extension of the strictness estimate to lower-dimensional sets. The quantitative and fractional-partition results are additional claims. No priority claim is made, and the paper has not been independently peer reviewed. The original Chinese text, scripts and numerical data are archived at \url{https://doi.org/10.5281/zenodo.25657561} and \url{https://github.com/mycotto/math/tree/main/related-problems/betke-weil}. The research manuscript and English adaptation were prepared with extensive AI assistance in mathematical exploration, drafting, checking and transcription. No AI system is listed as an author.

\end{document}